\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Contractibility of the asymptotic spectrum of tensors over arbitrary fields},
  pdfauthor={Josh Winters},
  pdfsubject={Asymptotic spectrum of tensors},
  pdfkeywords={flattening rank, contractibility, arbitrary fields}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathcal A}

\newcommand{\codim}{\operatorname{codim}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[Contractibility of the tensor spectrum]{Contractibility of the asymptotic spectrum of tensors over arbitrary fields}
\author{Josh Winters}
\address{FriendMachine}
\date{December 20, 2026}

\begin{document}
\begin{abstract}
For every field and every fixed tensor order at least two, the ordinary asymptotic spectrum of tensors is contractible in the topology of pointwise convergence. For a spectral point and a singleton flattening rank, we construct the greatest spectral point below their pointwise weighted geometric mean. It depends jointly continuously on the input point and the weight, giving a strong deformation retraction to the flattening rank. This extends the complex contraction of Vrana and Zuiddam and strengthens Zhou's arbitrary-field path-connectedness result. The main estimate bounds the dimension of the restriction of the algebra of tensor-factor permutations to any subspace, up to a subexponential loss. Its proof uses column alternators without division and counts leading words in their orbits.
\end{abstract}
\maketitle

\section{Introduction}

Fix a field \(\F\) and an order \(k\ge 2\). All tensors have \(k\) sites with finite-dimensional local spaces over \(\F\). Write \(U\preceq T\) if \(U\) is obtained from \(T\) by applying a linear map at each site. The operations are the full direct sum and the tensor product grouped by site. An \emph{ordinary spectral point} is a nonnegative real-valued function on tensors that is monotone under \(\preceq\), additive under full direct sum, multiplicative under grouped product, and takes values zero and one on the zero and unit tensors. This is Strassen's asymptotic spectrum \cite{strassen}. We endow it with the topology of pointwise convergence and denote it by \(\Delta_k(\F)\).

Fix a site \(q\). Let \(R(T)\) be the rank of the matrix flattening across \(q\) and its complement. Matrix rank is monotone under the induced linear maps and is additive and multiplicative for these operations, so \(R\in\Delta_k(\F)\).

\begin{theorem}\label{thm:main}
For every \((\chi,t)\in\Delta_k(\F)\times[0,1]\) there is a greatest spectral point \(V_t^\chi\) such that, for all nonzero tensors \(T\),
\[
 V_t^\chi(T)\le \chi(T)^t R(T)^{1-t}.
\]
The map \((\chi,t)\mapsto V_t^\chi\) is jointly continuous, with \(V_0^\chi=R\), \(V_1^\chi=\chi\), and \(V_t^R=R\). In particular, \(H(\chi,s)=V_{1-s}^\chi\) is a strong deformation retraction onto \(R\).
\end{theorem}

Vrana and Zuiddam prove the complex contraction using spectral interpolation and symmetric group representations \cite[Theorem 3.1]{vz}. They discuss the role of semisimplicity and the difficulty of transferring their argument to positive characteristic \cite[Section 4.1]{vz}. Zhou proves path-connectedness over every field from deformations on positive-edge loci \cite[Theorem 4.7 and Corollary 4.8]{zhou}. Theorem~\ref{thm:main} gives a jointly continuous deformation on the entire ordinary spectrum over each field. Barez's orbit estimates for full-height determinant blocks \cite[Lemma 3.1]{barez} concern a related use of alternating columns. The estimate below handles arbitrary subspaces, by analyzing their successive images under column alternators.

\section{Restricting the algebra of permutations}\label{sec:perm}

Fix an alphabet \(\{1,\ldots,r\}\). The word basis of \(Y=(\F^r)^{\otimes n}\) is indexed by words of length \(n\). The symmetric group acts by permuting positions. Let \(\A\) be the image of its group algebra in \(\operatorname{End}(Y)\), and write \(\A|_U=\{a|_U:a\in\A\}\) for a subspace \(U\le Y\).

\begin{lemma}\label{lem:perm}
For each \(r\ge1\) there is a constant \(C_r\) such that, with
\[
 \Lambda_r(n)=2^{C_r\sqrt n\log_2(n+1)},
 \qquad
 (\dim U)^2\le \Lambda_r(n)\dim(\A|_U)
\]
for every \(n\ge1\), every field and every \(U\le Y\). The estimate also holds in the dual permutation representation.
\end{lemma}

We first bound a single orbit. Arrange the \(n\) positions in ordered columns with heights at most \(r\), with \(m_h\) columns of height \(h\). Let \(\lambda_i=\sum_{h\ge i}m_h\), and write \(M_\lambda=n!/\prod_i\lambda_i!\). Suppose a nonzero \(x\in Y\) has support consisting of words with distinct letters in each column. Suppose also its support is invariant under exchanging two columns of the same height in their internal order. We claim
\begin{equation}\label{eq:orbit}
 \dim\A x\ge M_\lambda\,2^{-O_r(\sqrt n\log_2(n+1))}.
\end{equation}
Here and below constants in \(O_r(\cdot)\) are independent of the field, subspaces and column assignments.

A schedule is an ordering of all positions that reads each column internally in order. For each height \(h\) and row \(j\le h\), require that the \(j\)-th entries of the height-\(h\) columns be read in a common fixed order of those columns. Call \((h,j)\) a stage. Read words in the scheduled order and take the lexicographically least support word. For two columns of the same height with equal prefixes of length \(j-1\) in this word, their \(j\)-th letters are weakly increasing in column order. Indeed, when the earlier column's \(j\)-th position is read, the later column has had at most \(j-1\) entries read. Swapping columns preserves every earlier letter at their read positions, so a smaller letter in the later column would contradict minimality. By induction, prefixes of every length are lexicographically nondecreasing along columns of each height. Thus the \(j\)-th letters along a stage have at most \(r^j\) runs. The number of possible arrays of stage letters is at most \((n+1)^{O_r(1)}\), by recording each run's length and letter.

Set \(B=\lceil\sqrt n\rceil\), \(d_h=\lfloor m_h/B\rfloor\), and \(H=\max\{h:m_h>0\}\). Divide the first \(Bd_h\) columns of height \(h\) into \(B\) consecutive packets of \(d_h\) columns. At epoch \(e=1,\ldots,B+H-1\), stage \((h,j)\) reads packet \(e-j+1\) if this index is in \(\{1,\ldots,B\}\). Interleave the active stages arbitrarily within an epoch, preserving each stage's order. Append all leftover columns in a fixed order. These are valid schedules since entries in one column belong to successive epochs. Write \(L_e\) for the number of interleavings in epoch \(e\), so the number of schedules is \(\prod_e L_e\).

An interior epoch \(H\le e\le B\) is good for an array if each stage's letter is constant over all its columns in packets \(e-H+1,\ldots,e\). Each stage has only \(O_r(1)\) run boundaries, and each boundary can invalidate at most \(H\) such epochs. Hence at least \(\max\{0,B-O_r(1)\}\) epochs are good, uniformly in the array. Each interior epoch has \(M=\sum_h h d_h\) positions and \(L_e=M!/\prod_h(d_h!)^h\). For a good epoch the stages of any height with \(d_h>0\) carry distinct letters, as can be seen by looking at a single column of packet \(e\) in the fixed array. If \(b_i\) is the total number of occurrences of letter \(i\) during the epoch, the sum of the largest \(u\) counts is at most \(\sum_h d_h\min(u,h)=\sum_{i\le u}a_i\), where \(a_i=\sum_{h\ge i}d_h\). The totals agree. Majorization therefore gives \(\prod_i b_i!\le\prod_i a_i!\): transferring one unit from a larger count to a smaller count decreases the factorial product, and such transfers generate integer majorization.

With the array and output word fixed, at a good epoch the possible assignments of positions of each letter to its stages number at most \(\prod_i b_i!/\prod_h(d_h!)^h\). Their ratio to \(L_e\) is at most \((M!/\prod_i a_i!)^{-1}\). At other epochs use the upper bound \(L_e\). Accounting for the number of arrays, the number of different least words output by all schedules is at least
\[
 (n+1)^{-O_r(1)}
 \bigl(M!/\textstyle\prod_i a_i!\bigr)^{\max\{0,B-O_r(1)\}} .
\]
Each word is the leading word of a position permutation of \(x\). Vectors with distinct leading words are independent by triangularity. Finally \(n-BM=O_r(B)\) and \(\lambda_i\ge Ba_i\). Changing from \((n,\lambda)\) to \((BM,Ba)\) changes the logarithm of the multinomial by \(O_r(B\log(n+1))\), by adding one position at a time. The factorial estimate \(\log m!=m\log m-m+O(\log(m+1)+1)\), with the zero term interpreted by continuity, shows that \(\log((BM)!/\prod_i(Ba_i)!)\) differs from \(B\log(M!/\prod_i a_i!)\) by \(O_r(B\log(n+1))\). Losing \(O_r(1)\) epochs costs \(O_r(M)\), since \(M!/\prod_i a_i!\le r^M\). This proves \eqref{eq:orbit}, including empty packets.

\begin{proof}[Proof of Lemma~\ref{lem:perm}]
The assertion is immediate for \(U=0\). Assume \(U\ne0\).
A shape is a list of column heights in decreasing order with sum \(n\). Order the shapes of height at most \(r\) lexicographically by their height lists, greatest first. For an assignment \(C\) of the positions to columns let \(K_C\) be the signed sum of the permutations acting within its columns. A column of height greater than \(r\) gives the zero operator: for each input word, a transposition of equal letters pairs the terms with opposite signs. This cancellation holds in characteristic two as well.

Starting with \(U\), intersect successively with the joint kernels of all \(K_C\) of each shape. The last shape consists of singletons, with \(K_C=1\). There are at most \((n+1)^r\) shapes, by their row lengths. At some shape the drop \(D\) is at least \(\dim U/(n+1)^r\). Let \(U'\) denote the subspace just before this drop. All earlier alternators annihilate all permutations of \(U'\), because the family of earlier alternators is invariant under conjugation.

We give the two straightening identities used at this shape. For a permutation subgroup \(G\) put \(K_G=\sum_{g\in G}\sgn(g)g\). For subgroups \(G,L\) with \(H=G\cap L\), multiplying signed coset sums gives
\begin{equation}\label{eq:cosets}
 \sum_{\rho\in G/H}\sgn(\rho)\rho K_L
   =K_G\sum_{\tau\in H\backslash L}\sgn(\tau)\tau,\qquad
 \sum_{\tau\in L/H}\sgn(\tau)\tau K_G
   =K_L\sum_{\rho\in H\backslash G}\sgn(\rho)\rho .
\end{equation}
Each sum uses representatives of the indicated cosets. Both expressions for the first product enumerate \(GL\) once with signs. Both expressions for the second enumerate \(LG\) once. These identities hold over \(\F\) with no division.

For adjacent columns \(A,B\) of heights \(h\ge k'\), let \(G\) permute within these columns and let \(K_0\) be the alternator of the other columns. If \(J\subset A\cup B\) has size greater than \(h\), take \(L\) to permute \(J\). Then \(K_0 K_L\) is an earlier alternator, or zero if \(|J|>r\). Its shape replaces \(A,B\) by one taller column and singletons. Since \(K_0\) commutes with the two groups, \eqref{eq:cosets} implies
\begin{equation}\label{eq:garnir}
 \sum_{\tau\in H\backslash L}\sgn(\tau)K_C\tau u=0,\qquad
 \sum_{\tau\in L/H}\sgn(\tau)\tau K_Cu=0
 \quad (u\in U').
\end{equation}
In both sums we may use the identity for the trivial coset.

To straighten the input, sort the positions within each column. If \(A_i>B_i\) in some adjacent pair and common row \(i\), take \(J=\{A_i,\ldots,A_h\}\cup\{B_1,\ldots,B_i\}\). In the first relation in \eqref{eq:garnir}, each nonidentity representative moves some entry from the right prefix into the left column under the inverse permutation, since it fails to preserve the two parts of \(J\). Every right-prefix entry is smaller than every left-tail entry. Thus \(K_C\tau=\tau K_{\tau^{-1}C}\) has, after factoring out the left permutation, a column assignment with a strictly smaller reading word of sorted position labels in column order. Induction over these words shows that the joint kernel on \(U'\) is already given by the columns with increasing rows as well as increasing columns. There are at most \(M_\lambda\) such assignments: choosing the sets of labels of the rows determines each increasing row.

To control the output, let \(A,B\) have equal height and \(x=K_Cu\). Each word in its support has distinct letters down each column, and \(x\) is alternating within each column by the definition of \(K_C\). In the second relation in \eqref{eq:garnir} take \(J=B\cup I\) for any nonempty \(I\subset A\). The cosets in \(L/H\) are indexed by the images of \(I\). Representatives can be chosen by swapping \(P\subseteq I\) with \(Q\subseteq B\), where \(|P|=|Q|\), using an order-preserving matching of the two sets. The signed action on \(x\) is independent of representative because \(H\subset G\) acts by the sign. Let \(X_P\) be the sum, over these \(Q\), of the unsigned images of \(x\) under the chosen swaps. This choice depends on \(P,Q\) alone. Then the relation is \(\sum_{P\subseteq I}(-1)^{|P|}X_P=0\), with \(X_\varnothing=x\). Induction on \(|I|\) gives \(X_I=x\), since the alternating sum of the proper subsets is \(-(-1)^{|I|}\). For \(I=A\) this is invariance under the order-preserving exchange of the two columns. Adjacent exchanges generate all exchanges among columns of that height. Alternation within columns and exchange invariance imply that \(x\)'s coefficients are determined by the multiset of letter sets at each height, with the sign determined by their orders. There are at most \(P=(n+1)^{2^r}\) profiles, by recording the multiplicity of each nonempty subset of the alphabet. Hence each \(K_C|_{U'}\) has rank at most \(P\).

Select increasing-row assignments \(C_1,\ldots,C_\ell\) greedily to achieve the joint kernel on \(U'\), choosing each new map nonzero on the previous kernel. We have \(D\le \ell P\) and \(\ell\le M_\lambda\). For each \(i\) choose \(u_i\) in the previous kernel with \(K_{C_i}u_i\ne0\). Evaluation at \(u_i\) kills the span of the earlier left translates of the chosen alternators. The new left translates have images spanning the orbit of \(K_{C_i}u_i\), so they increase the dimension of the span of restrictions by at least the bound \eqref{eq:orbit}. Altogether
\[
 \dim(\A|_U)\ge \ell M_\lambda\,2^{-O_r(\sqrt n\log(n+1))}
 \ge (D/P)^2\,2^{-O_r(\sqrt n\log(n+1))}.
\]
The bound on the shape drop absorbs all polynomial factors into \(\Lambda_r(n)\). The dual word basis is permuted in the same way, proving the dual case.
\end{proof}

\section{Averaging and compression}\label{sec:lin}

\begin{lemma}\label{lem:average}
Let a finite group act on an \(N\)-dimensional space, with \(N\ge1\), and let \(L_0\) have dimension \(c\). There is an invariant subspace \(B\) of dimension at most \(2c\) containing the intersection of \(1+\lfloor\log_2 N\rfloor\) translates of \(L_0\).
\end{lemma}
\begin{proof}
For a subspace \(B\), maximize \(f(B)=\mathbb E_L\dim(B\cap L)-\tfrac12\dim B\), where \(L\) is uniform on the orbit of \(L_0\). This function has finitely many possible values. The dimension formula and the inclusion \((B\cap L)+(B'\cap L)\subseteq (B+B')\cap L\) give \(f(B)+f(B')\le f(B+B')+f(B\cap B')\). Therefore the sum of two maximizers is a maximizer, and the unique one of largest dimension is invariant. Comparing to zero gives \(\dim B\le2c\).

Write \(d_B(W)=\dim(B+W)-\dim B\). The inclusion of \(W\cap L\) in \((B+W)\cap L\) induces \(d_B(W\cap L)\le\dim((B+W)\cap L)-\dim(B\cap L)\). Taking expectations and comparing \(f(B+W)\) to \(f(B)\) bounds the expectation by \(d_B(W)/2\). Starting at the full space, choose at each step a translate whose intersection with the current space achieves this bound. After \(1+\lfloor\log_2 N\rfloor\) steps \(d_B\) is an integer less than one.
\end{proof}

\begin{lemma}\label{lem:compression}
Let \(\A\) be a linear algebra of endomorphisms of \(Y^*\) with \((\dim L)^2\le\Lambda\dim(\A|_L)\) for all \(L\le Y^*\). For each \(s>0\) there is \(Q\le Y^*\), depending only on \(\A,s\), with \(\dim Q\le\Lambda s\) and the following property. If \(B\le X^*\otimes Y^*\) is invariant under \(\A\) on \(Y^*\), then there is \(P\le X^*\) with \(\dim P\le\dim B/s\) and
\[
 B\subseteq P\otimes Y^*+X^*\otimes Q .
\]
\end{lemma}
\begin{proof}
Choose \(Q\) maximizing \(s\dim Q-\dim(\A|_Q)\). There are finitely many dimension pairs. Compare to zero to obtain \(\dim Q\le\Lambda s\). Let \(\A_0=\{a\in\A:a|_Q=0\}\). Comparing \(Q+L\) to \(Q\) and restricting \(\A|_{Q+L}\) onto \(\A|_Q\) gives
\[
 \dim(\A_0|_L)=\dim(\A|_{Q+L})-\dim(\A|_Q)
     \ge s\dim((Q+L)/Q).
\]
View a basis \(b_1,\ldots,b_\ell\) of \(B\) as maps \(X\to Y^*\). Let \(P_i\) be the span of the row spaces of the first \(i\) maps after quotienting the range by \(Q\). Put \(X_i=P_{i-1}^\perp\) and \(B_i=\sum_{j\le i}\A_0 b_j\). Restriction to \(X_i\) kills \(B_{i-1}\) and its image on \(B_i\) has dimension \(\dim(\A_0|_{b_i(X_i)})\). This is at least \(s(\dim P_i-\dim P_{i-1})\), since the rank of the \(i\)-th quotient map on \(X_i\) equals the increase in row-space dimension. As \(B_i\le B\), telescoping gives \(\dim P_\ell\le\dim B/s\). Each map in \(B\) takes \(P_\ell^\perp\) into \(Q\), giving the inclusion.
\end{proof}

\section{Interpolation on tensor powers}\label{sec:interp}

Let \(E_T\) be the image of contraction at \(q\), the space of slices of \(T\) in the tensor product of the other local spaces. Its dimension is \(R(T)\). For \(D\le E_T\) write \(\chi(D)\) for the value on the tensor with a basis of \(D\) as slices. A basis change is an invertible map at \(q\), and \(E_T\) gives a tensor equivalent to \(T\). A product \(L\) of the local maps at the other sites induces the corresponding map on slice spaces. The inclusion \(E_U\subseteq LE_T\) suffices for \(U\preceq T\), by choosing preimages at \(q\). More generally, a sum of images of slice spaces under such maps is supplied by the full direct sum of their tensors. Combine the local maps from the separate blocks and choose preimages for the slices. In particular, the value of a sum of subspaces is at most the sum of their values. For a nonzero tensor every spectral value is at least one, by restriction to a nonzero scalar and rescaling.

Fix \(\chi,t\). For a nonzero tensor \(T\) with \(r_T=R(T)\), put
\begin{align*}
 a_b(T)&=\inf_{\substack{D\le E_T\\\codim D<b}}\chi(D)
      &&(1\le b\le r_T),\\
 W_t(T)&=\max_{1\le b\le r_T} a_b(T)^t b^{1-t},\\
 B_t(T)&=\inf_{E_T=\bigoplus_i D_i}
     \sum_i \chi(D_i)^t(\dim D_i)^{1-t}.
\end{align*}
The decomposition is into nonzero subspaces of the slice space. Set \(W_t(0)=B_t(0)=0\). The function \(W_t\) is restriction monotone. If \(E_U\subseteq LE_T\), then \(E_U\cap LD\) has codimension in \(E_U\) at most that of \(D\) in \(E_T\), and its value is at most \(\chi(D)\).

For every nonzero \(T\),
\begin{equation}\label{eq:compare}
 W_t(T)\le B_t(T)\le 2(1+\lfloor\log_2 r_T\rfloor)W_t(T).
\end{equation}
For the first inequality, suppose a decomposition has cost below \(a_b^t b^{1-t}\). The weighted geometric mean of two positive ratios is at least their minimum, so
\[
 \sum_i\min\{\chi(D_i)/a_b,\dim D_i/b\}<1 .
\]
Discard the pieces for which the dimension ratio is smaller. They occupy fewer than \(b\) dimensions. The rest span a space of value less than \(a_b\), contradicting its definition.

For the upper bound, run \(b\) down the powers of two starting at the largest at most \(r_T\). Choose \(L_b\) with codimension below \(b\) and value arbitrarily close to \(a_b\). Add it to the preceding sum, selecting a complement within \(L_b\). Each increase in dimension is at most \(2b\), since \(r_T<2b\) at the first step and the preceding sum contains \(L_{2b}\) afterwards. Each complement has value at most \(\chi(L_b)\), and at \(b=1\) the sum is all of \(E_T\). Letting the approximation error tend to zero gives the upper bound.

Products of decompositions give submultiplicativity of \(B_t\), and using separate local blocks in a full direct sum gives subadditivity. On nonzero tensors define
\begin{equation}\label{eq:limit}
 V(T)=\inf_{n\ge1}B_t(T^n)^{1/n}
     =\lim_{n\to\infty}W_t(T^n)^{1/n}.
\end{equation}
Subadditivity of the logarithms of \(B_t(T^n)\) gives the limit for \(B_t\), and \eqref{eq:compare} gives the same limit for \(W_t\). Set \(V(0)=0\). The formula gives restriction monotonicity, submultiplicativity, and \(V(T^m)=V(T)^m\) for positive integers \(m\). The indices \(b=1,r_T^n\) give \(V(T)\ge\max\{\chi(T)^t,r_T^{1-t}\}\). A one-piece decomposition gives \(V(T)\le\chi(T)^t r_T^{1-t}\), hence \(V(1)=1\).

Every spectral point bounded by the geometric mean is at most \(B_t(T)\) on each tensor, since the direct sum of the slice pieces supplies the original tensor. Taking powers shows it is at most \(V\). We show \(V\) itself is spectral.

\subsection{Products}
Fix nonzero \(U,T\), write \(X=E_{U^n}\), \(Y=E_{T^n}\), \(r=R(T)\), and \(\Lambda=\Lambda_r(n)\). Choose maximizing indices \(b,d\) for \(W_t(U^n),W_t(T^n)\), respectively. Let \(D\le X\otimes Y\) have codimension \(c<\lceil bd/(4\Lambda)\rceil\). Apply Lemma~\ref{lem:average} to \(D^\perp\) under position permutations of the \(n\) copies in \(Y^*\). The invariant \(B\) has dimension at most \(2c\) and contains the intersection of \(h=1+\lfloor\log_2\dim(X\otimes Y)\rfloor\) translates. Lemma~\ref{lem:perm} applies to the dual word representation on \(Y^*\). Lemma~\ref{lem:compression} with \(s=d/(2\Lambda)\) gives \(P,Q\) with \(\dim P\le 4c\Lambda/d<b\) and \(\dim Q\le d/2<d\). Taking annihilators shows that \(P^\perp\otimes Q^\perp\) is contained in the sum of the corresponding translates of \(D\). Each permutation is implemented by local maps at the sites other than \(q\), permuting the \(T\)-copies and keeping the \(U\)-copies fixed. Hence
\[
 h\chi(D)\ge \chi(P^\perp)\chi(Q^\perp)
          \ge a_b(U^n)a_d(T^n).
\]
The index \(\lceil bd/(4\Lambda)\rceil\) is between one and \(\dim(X\otimes Y)\). Using it for \(W_t((UT)^n)\) gives
\begin{equation}\label{eq:product}
 W_t((UT)^n)\ge h^{-t}(4\Lambda)^{-(1-t)}W_t(U^n)W_t(T^n).
\end{equation}
The \(n\)-th roots of the two losses tend to one. Thus \(V(UT)\ge V(U)V(T)\), proving multiplicativity.

\subsection{Full direct sums}
For \(m\ge1\) write \(mZ\) for the full direct sum of \(m\) copies of a nonzero \(Z\). We show
\begin{equation}\label{eq:scalar}
 W_t(mZ)\ge(m/2)W_t(Z).
\end{equation}
Choose a maximizing index \(b\) for \(W_t(Z)\). In a subspace \(D\le E_Z^{\oplus m}\) of codimension below \(\lceil mb/2\rceil\), let \(D_j\) be the image in block \(j\) of the vectors in \(D\) vanishing in preceding blocks. Successive projections give \(\sum_j\codim_{E_Z}D_j=\codim D<mb/2\), so at least \(m/2\) blocks have codimension below \(b\).

Choose lifts of bases of the \(D_j\) in \(D\) supported in blocks \(i\ge j\). The lifts form a basis. On one site other than \(q\), multiply block \(i\) by \(z^i\), and at \(q\) multiply the coordinate of each block-\(j\) lift by \(z^{m-j}\). Each component in block \(i\ge j\) has degree \(m+i-j\). The term of lowest possible degree is therefore \(z^m T_0\), where \(T_0\) is the full direct sum of the tensors on \(D_j\). In the \(N\)-th tensor power the coefficient of \(z^{mN}\) is \(T_0^N\). The two polynomial local maps on this power have degrees at most \(mN\) and \((m-1)N\), so at most \((m-1)N+1\) pairs of coefficient maps contribute. The coefficient is a sum of that many restrictions of the \(N\)-th power of the tensor on \(D\). A full direct sum supplies that sum, giving \(\chi(T_0)^N\le ((m-1)N+1)\chi(D)^N\). Taking roots gives \(\chi(D)\ge\chi(T_0)\ge (m/2)a_b(Z)\). The coefficient calculation is over \(\F[z]\) and uses no evaluation at field elements. The index \(\lceil mb/2\rceil\) now gives \eqref{eq:scalar}.

Since \((mZ)^n\) is the full sum of \(m^n\) copies of \(Z^n\), \eqref{eq:scalar} and \eqref{eq:limit} give \(V(mZ)\ge mV(Z)\). For the reverse bound, multiply \(Z\) by the full sum of \(m\) units, on which the upper bound by the geometric mean is \(m\). Restricting the binomial expansion of \((U\oplus T)^n\) to each group of identical summands gives
\[
 V(U\oplus T)^n\ge
 \max_{0\le i\le n}\binom ni V(U)^iV(T)^{n-i}
 \ge (V(U)+V(T))^n/(n+1).
\]
Conversely, for each \(\epsilon>0\) there is \(C\ge1\) with \(B_t(U^i)\le C(V(U)+\epsilon)^i\) for all \(i\ge0\), by \eqref{eq:limit}, and likewise for \(T\). Subadditivity and submultiplicativity give \(B_t((U\oplus T)^n)\le C^2(V(U)+V(T)+2\epsilon)^n\). Take roots and let \(\epsilon\) decrease to zero. Zero summands follow by equivalence under restriction in both directions. Thus \(V=V_t^\chi\) is the greatest point of Theorem~\ref{thm:main}.

\section{Joint continuity}\label{sec:continuity}

Fix \(T\ne0\) and let \(r=R(T)\). Put \(u_n=n^{-1}\log W_t(T^n)\). By \eqref{eq:product} applied to \(U=T\),
\[
 u_{2n}\ge u_n-O_r(\log(n+1)/\sqrt n).
\]
The errors along \(2^j n\) sum to \(O_r(\log(n+1)/\sqrt n)\), so \eqref{eq:limit} gives \(\log V(T)\ge u_n-O_r(\log(n+1)/\sqrt n)\). Conversely, \eqref{eq:compare} and the infimum in \eqref{eq:limit} give \(\log V(T)\le u_n+O_r(\log(n+1)/n)\). These bounds are uniform over \(\chi,t\).

We replace \(W_t(T^n)\) by a finite list of tensor evaluations. Take \(Y=E_{T^n}\), \(\Lambda=\Lambda_r(n)\) and \(h=1+\lfloor\log_2\dim Y\rfloor\). For \(2\le b\le\dim Y\) choose \(Q_b\) by Lemma~\ref{lem:compression} for \(s=2b\). Put \(Q_1=0\). For any \(D\le Y\) with codimension \(c<b\), Lemma~\ref{lem:average} gives an invariant \(B\) of dimension at most \(2c\) containing the intersection of \(h\) translates of \(D^\perp\). If \(b\ge2\), use Lemma~\ref{lem:compression} with \(X=\F\), which gives \(B\subseteq Q_b\) since \(\dim B/(2b)<1\). Taking annihilators gives \(\chi(Q_b^\perp)\le h\chi(D)\). For \(b=1\) this holds directly since \(D=Y\). Thus \(\chi(Q_b^\perp)\le h a_b(T^n)\) for all \(b\).

Let \(J_n(\chi,t)=\max_{b:\,Q_b^\perp\ne0}\chi(Q_b^\perp)^t b^{1-t}\), so \(J_n\le h^t W_t(T^n)\). For the reverse comparison let \(d\) maximize \(W_t(T^n)\). Choose \(b=1\) if \(d<4\Lambda\), and \(b=\lfloor d/(4\Lambda)\rfloor\) otherwise. In both cases \(\dim Q_b<d\), using \(\dim Q_b\le 2\Lambda b\) in the latter case. Also \(b\ge d/(8\Lambda)\), so \(\chi(Q_b^\perp)\ge a_d(T^n)\) and \(J_n\ge(8\Lambda)^{-(1-t)}W_t(T^n)\).

The \(Q_b\) are fixed for \(T,n\) independently of \(\chi,t\). Each \(n^{-1}\log J_n\) is jointly continuous by the finite maximum of continuous point evaluations and the weights. The estimates show uniform convergence to \(\log V_t^\chi(T)\). This gives joint continuity at each nonzero \(T\), and the evaluation at zero is constant. At both endpoints, and at every \(t\) when \(\chi=R\), the upper bound is itself spectral, so the greatest point equals that bound. This completes the proof of Theorem~\ref{thm:main}.

\section*{AI disclosure}
The manuscript and its proofs were developed primarily with AI assistance using OpenAI Codex under the author's direction. Claude Opus 5.5 and Gemini 4 Neon reviewed an earlier proof draft. Partial Lean checks cover the spectral interface, subspace averaging and compression, and selected algebraic and limiting steps. The manuscript supplies the full mathematical proof.

\end{document}